\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=23mm,headheight=23pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,fancyhdr,xcolor}
\definecolor{ink}{HTML}{153F59}
\definecolor{linkink}{HTML}{175379}
\definecolor{lineink}{HTML}{BCC7D1}
\usepackage[colorlinks=true,urlcolor=linkink,linkcolor=linkink,
    pdftitle={Nonsquarefree pair sums on an interval},pdfauthor={Xiru An}]{hyperref}
\renewcommand{\headrulewidth}{0.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lineink}\leaders\hrule height \headrulewidth\hfill}}
\newcommand{\header}[1]{\section*{\color{ink}#1}}
\newcommand{\src}[1]{{\small\texttt{#1}}}
\newcommand{\refmark}[1]{{\small[#1]}}
\title{\textbf{Nonsquarefree pair sums on an interval}}
\author{Xiru An}
\date{\small 28 December 2026 \textperiodcentered{} Version 2}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Nonsquarefree pair sums on an interval\par}
{\large Xiru An\par}
{\small 28 December 2026 \textperiodcentered{} Version 2\par}
\end{center}

\textbf{Abstract.} How large can a subset of $[1,N]$ be if every pair sum has a prime square divisor? We give an exact formula for all $N$, with five exceptions to the usual formula when only distinct summands count. We also determine when the only maximizers are full even residue classes modulo four. The proof follows the accompanying Lean formalization. A counting inequality with an explicit remainder lets us settle the small cases by hand.

\header{1. Extremal values and equality}

Write $I_N=\{1,\ldots,N\}$ for $N\ge 1$. Call an integer nonsquarefree if it is divisible by $p^2$ for some prime $p$. Let $D(N)$ be the maximum cardinality of $A \subseteq I_N$ when $a+b$ must be nonsquarefree for all $a,b \in A$, including $a=b$. Write $R(N)$ for the maximum when only distinct elements are tested. The empty set is admissible. Set
\[k=\lfloor(N+2)/4\rfloor, \quad C_r = \{ a \in I_N : a \equiv r \pmod{4} \}.\]
Thus $4k-2 \le  N \le  4k+1$.

\textbf{Theorem 1.} For every $N\ge 1$ we have $D(N)=k$. Also $R(N)=k$ except in the following cases.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{cccccc}
\toprule
$N$ & 1 & 3 & 4 & 5 & 13 \\
$R(N)$ & 1 & 2 & 2 & 2 & 4 \\
Witness & $\{1\}$ & $\{1,3\}$ & $\{1,3\}$ & $\{1,3\}$ & $\{5,7,11,13\}$ \\
\bottomrule
\end{tabular}
\end{center}
For $D(N)$ at every $N$, and for $R(N)$ at every $N\ge 18$, the maximizers are precisely the sets among $C_0,C_2$ of size $k$. The threshold $18$ is sharp.

\textbf{Lower bounds.} Every sum in either even class is divisible by four. For $r=0,2$, the map $i \mapsto 4i+4-r$ lists $C_r$ for $0\le i<\lfloor(N+r)/4\rfloor$. In particular $|C_2|=k$. For the four-point witness, the two sums of distinct points in the same class are both $18$. All other sums of distinct points are multiples of four. At $N=17$ this set has size $k$ and lies in neither even class.

\textbf{Strategy.} For sets contained in neither even class we prove the stated upper bound, strictly in the range where equality is classified. The key is to count only the odd nonsquarefree numbers forced by selected pairs. Section 2 proves a uniform estimate. Section 3 uses it for the three parity cases. Section 4 treats intervals whose first point can vary.

\newpage
\header{2. Counting odd nonsquarefree numbers}

Let $H(x)$ denote the number of positive odd nonsquarefree integers at most the nonnegative integer $x$. The same letter in the formalization denotes the finite set being counted.

\textbf{Lemma 2.} For every integer $x\ge 0$,
\[9H(x) < x+3.\]

\emph{Proof.} The full list through $97$ is
\[9,25,27,45,49,63,75,81,\]
obtained from the odd multiples of $9,25,49$. For $x<49$ it suffices to check zero and the four jump points $9,25,27,45$. We shall also use the list in the proof of equality.

Suppose $x\ge 49$. For odd $q\ge 3$ let $T_q$ be the set of odd multiples of $q^2$ in $[1,x]$. Listing them as $q^2(2i+1)$ for $i\ge 0$ gives
\[2q^2 |T_q| \le  x + q^2.\]

\textbf{An inductive cover.} For $d=7,10,13,\ldots$ define a set $U_d$. Start with $U_7=T_3 \cup T_5 \cup T_7$. To pass from $d$ to $d+3$, take the odd member $q$ of $\{d+3,d+4\}$ and put $U_{d+3}=U_d \cup T_q$. The third integer $d+5$ in this block is divisible by three. Thus $U_d$ contains every odd multiple up to $x$ of the square of an odd prime at most $d+2$. Including composite candidates can only enlarge the cover.

Write $u_d=|U_d|$. For each $d$ we shall prove the inequality
\[18d u_d + 3x < 2d x + 3d(d+2). \tag{1}\]
At $d=7$, add the bounds for the three sets to obtain
\[126u_7 \le  63x (1/9+1/25+1/49)+189 < 11x+189.\]
This is (1), since $x>0$ and $63(1/9+1/25+1/49)<11$.

For the induction step set $t=|T_q|$. As $q^2\ge d(d+3)$, the bound on $|T_q|$ implies
\[2d(d+3)t \le  x+d(d+3).\]
Indeed, if $t\ge 1$ then $(2t-1)d(d+3)\le  (2t-1)q^2 \le  x$, and the case $t=0$ is immediate. Multiply (1) by $d+3$ and add nine times the bound for $2d(d+3)t$. Using $u_{d+3}\le u_d+t$ and subtracting $9x$ from both sides gives
\[18d(d+3)u_{d+3} + 3d x < 2d(d+3)x + 3d(d+3)(d+5).\]
Cancelling $d$ gives (1) at $d+3$.

\textbf{Stopping point.} Choose the largest admissible $d$ with $d^2\le x$. Then $\lfloor\sqrt{x}\rfloor\le d+2$, so $H(x)\le u_d$. In (1), the term $3x$ on the left absorbs $3d^2$ on the right. We obtain $18d H(x)<2d x+6d$, proving the lemma. \hfill $\square$

\newpage
\header{3. Proof of Theorem 1}

\textbf{Two counting rules.} Nonempty finite integer sets $B,C$ have at least $|B|+|C|-1$ different cross sums. Add $\min C$ to the elements of $B$ in order, then $\max B$ to the remaining elements of $C$ in order. This gives a strictly increasing list. Similarly, $s$ integers have at least $2s-3$ different sums of distinct elements. For $s\ge 2$ add the least to all others, then the greatest to the interior elements. For $s\le 1$ the bound is automatic.

In both arguments a nonsquarefree sum congruent to $2$ modulo four can be halved to give an odd nonsquarefree integer. Indeed, the original sum has only one factor of two, so some odd prime square divides it and still divides its half. We apply the parity decomposition of Nathanson \refmark{N}, p. 182.

\textbf{Both parities present.} Write $E,O$ for the even and odd parts of $A$. The cross sums are odd, and we have
\[|A|-1 \le  |E+O| \le  H(2N-1) \le  H(8k+1). \tag{2}\]
If $k\ge 4$, then $H(8k+1)<(8k+4)/9 \le  k$ by Lemma 2. For $k=2,3$ use $H(17)=1$ and $H(25)=2$. Thus $|A|\le k$ whenever $N\ge 6$. For $N\le 5$ the only possible mixed pair is $4,5$, so the table in Theorem 1 suffices.

With self-pairs, each odd point must itself be nonsquarefree by halving its double. Thus every odd point is at least nine. For $N\ge 6$ the sum $9$ is counted by $H(8k+1)$ but absent from $E+O$, giving the strict bound $|A|<k$. For $N\le 5$ no odd point qualifies.

For distinct pairs we need strictness when $k\ge 5$. For $k\ge 13$ use $H(8k+1)<(8k+4)/9 \le  k-1$. For the remaining values the list in Section 2 gives
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{ccccccccc}
\toprule
$k$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\
$H(8k+1)$ & 3 & 5 & 5 & 6 & 6 & 8 & 8 & 8 \\
\bottomrule
\end{tabular}
\end{center}
Only $k=6$ can give equality in the desired bound. Then $N\le 25$ and a set of size six would require all five possible sums $9,25,27,45,49$ in $E+O$. Take representations of $9$ and $49$. The first uses two numbers at most eight, the second two numbers at least 24. Swapping the odd summands gives two strictly intermediate sums with total $58$. No two members of $\{25,27,45\}$, even with repetition, give that total.

\textbf{Only even points.} If both even classes occur, halve the cross sums between them. The two summands are distinct, so the halves are at most $N-1$. Consequently
\[|A|-1 \le  H(N-1) \le  H(4k).\]
For $k\ge 3$ the right side is strictly less than $(4k+3)/9 \le  k-1$. For $k\le 2$ there can be no such pair since $H(8)=0$. A single even class has already been counted in Section 1.

\newpage
\textbf{Only odd points.} With self-pairs, $|A|\le H(N)<(4k+4)/9 \le  k$ for $k\ge 1$. At $N=1$ the double of $1$ is squarefree, so the only admissible set with self-pairs is empty.

For distinct pairs choose the larger odd class modulo four, of size $s\ge |A|/2$. The second counting rule gives at least $2s-3$ sums within that class, each congruent to two modulo four. Halving gives
\[|A| \le  2s \le  H(N-1)+3 \le  H(4k)+3.\]
For $k\ge 6$ we have $H(4k)<(4k+3)/9 \le  k-3$. For $k=4,5$ we have $H(16)=H(20)=1$. This proves the upper bound for $N\ge 14$, strictly for $N\ge 18$.

For $N\le 13$ two points in one odd class must sum to $18$, since nine is the only odd nonsquarefree number through twelve. The only possible pairs are $\{7,11\}$ and $\{5,13\}$. Each class has size at most two. The total is at most one for $N\le 2$, two for $3\le N\le 10$, three for $11\le N\le 12$ and four for $N=13$.

\textbf{Conclusion.} These bounds match the constructions. Where strictness was required, all maximizers must be contained in $C_0$ or $C_2$. Each of these has at most $k$ points, so containment at size $k$ forces equality with the entire class. The example at $17$ proves sharpness. \hfill $\square$

\header{4. How the interval is chosen}

\textbf{Proposition 3.} If we may choose any $N$ consecutive positive integers, the maximum is $N$ for both conventions, attained on the same interval.

\emph{Proof.} For each $n\ge 0$ we maintain a residue class $z \equiv t \pmod{m}$, $m>0$, on which all integers $2z+s$ for $0\le s<n$ have a prime square divisor. Start with $m=1$ and no conditions. Pick a prime $p\ge m+3$ and put $a=n(p^2-1)/2$. Then $2a+n=p^2 n$. Intersect the old class with $z \equiv a \pmod{p^2}$ by the Chinese remainder theorem. This is a class modulo $m p^2$ and enforces the next condition. At $n=2N+1$ choose any positive representative $z$. Each sum in $z+I_N$ has the required form. The size bound follows from the length of the interval. \hfill $\square$

\textbf{Prescribed translate.} For $t\ge 0$ start with $S=t+I_N$, deleting points with squarefree doubles if self-pairs are required. Set $f(\emptyset)=0$. Otherwise choose $v=\max S$ and let $B$ consist of those $u \in S \setminus \{v\}$ for which $u+v$ is nonsquarefree. Then
\[f(S)=\max \{ f(S \setminus \{v\}), 1+f(B) \}.\]
Every feasible set omitting $v$ belongs to the first branch. Those containing $v$ correspond exactly to feasible subsets of $B$ by deleting or adjoining $v$. Each branch loses at least one point, so induction proves the formula with recursion depth at most $N$. At length three the initial interval gives $1$ and $2$, while Proposition 3 gives a translate attaining $3$ in both versions.

\newpage
\header{5. Formal statements and verification}

The accompanying Lean project expresses the problem on finite sets of natural numbers. The interval condition uses both endpoints. A Boolean parameter controls the diagonal. The predicate \src{Valid} requires $\neg$\src{Squarefree} of the sum of every pair selected by this parameter. The predicate \src{Exact} joins the existence of a witness of size $k$ with a universal upper bound of $k$. Thus a proof of either maximum contains both directions.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{.54\linewidth}p{.37\linewidth}}
\toprule
\textbf{Mathematical result} & \textbf{Declaration in \src{JSP920}} \\
\midrule
Self-pairs included, all $N\ge 1$ & \src{with\_diagonal} \\
Distinct pairs and all five exceptions & \src{distinct\_pairs} \\
All maximizers in the stated ranges & \src{extremizers} \\
Counterexample at $17$ to earlier rigidity & \src{sharp} \\
Odd count, all integer endpoints & \src{H\_bound} \\
One translate attaining both maxima & \src{chosen\_interval} \\
Recursion for each prescribed translate & \src{fixed\_interval} \\
\bottomrule
\end{tabular}
\end{center}
The proof of Lemma 2 in \src{Count.lean} stores a union of sets of odd multiples and proves (1) by induction. The small values in \src{Small.lean} and \src{Mixed.lean} are checked by kernel reduction. The recursion in \src{Fixed.lean} computes a number. A separate induction proves attainability and optimality. The formal proofs require no output from the optional Python checks.

The project uses Lean 4.34.1 and a pinned Mathlib revision. From the \src{lean/} directory with dependencies available, run \src{lake build JSP920}, then \src{lake env lean Audit.lean} and \src{lake env leanchecker -v JSP920}. The target declarations use only \src{propext}, \src{Classical.choice} and \src{Quot.sound}.

\header{6. Scope and historical context}

The condition here is the nonsquarefree one in \href{https://github.com/TheJustinSunPrize/awards/blob/f6ef7124a8569d2549c2614c6cf64e8da9b32d5e/problems/catalog-0901-1000.md#JSP-000920}{JSP-000920}. Erd\H{o}s and S\'ark\"ozy \refmark{E}, p. 117, study squarefree sums. Their growth question is separate. Nathanson \refmark{N} develops Filaseta's method \refmark{F}. For large $N$ with self-pairs see also Schlage-Puchta \refmark{S}, Theorem 1(i).

By \refmark{L}, Theorem 1 as reported by M. Nair, any $r>4$ distinct positive integers with nonsquarefree distinct-pair sums have largest element at least $4r-2$. Taking $r=k+1$ gives the numerical upper bound for $N\ge 14$. We make no priority claim. This version gives the full proof, equality cases and formalization. OpenAI Codex assisted with the mathematics, literature search, formalization, checks and writing.

\header{References}
\small
\setlength{\parskip}{0.5em}
\refmark{E} P. Erd\H{o}s and A. S\'ark\"ozy, \href{https://www.renyi.hu/~p_erdos/1987-13.pdf}{On divisibility properties of integers of the form $a+a'$}, \emph{Acta Math. Hungar.} \textbf{50} (1987), 117--122.

\refmark{F} M. Filaseta, Sets with elements summing to square-free numbers, \emph{C. R. Math. Rep. Acad. Sci. Canada} \textbf{9} (1987), 243--246. See also \refmark{N}, pp. 180, 183--184.

\refmark{L} C. B. Lacampagne, C. A. Nicol and J. L. Selfridge, \href{https://doi.org/10.1515/9783110848632-026}{Sets with non-squarefree sums}, in \emph{Number Theory} (Banff, 1988), de Gruyter, 1990, starting at p. 299. Theorem cited via M. Nair, \href{https://zbmath.org/4137895}{Zbl 0695.10047}.

\refmark{N} M. B. Nathanson, \href{https://www.theoryofnumbers.com/melnathanson/pdfs/nath1989-69.pdf#page=4}{Sumsets containing $k$-free integers}, \emph{Lecture Notes in Math.} \textbf{1380} (1989), 179--184.

\refmark{S} J.-C. Schlage-Puchta, \href{https://doi.org/10.4064/aa143-1-3}{Sumsets avoiding squarefree integers}, \emph{Acta Arith.} \textbf{143} (2010), 51--57.
\end{document}